\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{The Robinson--Schensted Correspondence, Frobenius--Young Identity, and Viennot Symmetry in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{YoungRSK.lean}, namespace \texttt{YoungRSK}, 5{,}614 lines, 244{,}975 bytes) of the Robinson--Schensted correspondence between permutations and pairs of same-shape standard Young tableaux, together with the Frobenius--Young sum-of-squares identity $\sum_{\lambda \vdash n} (f^{\lambda})^2 = n!$, Viennot's geometric shadow-line proof of the symmetry theorem $\mathrm{RS}(\pi^{-1}) = (Q, P)$, and the resulting involution count identity $\#\{\pi \in S_n : \pi^{-1} = \pi\} = \sum_{\lambda \vdash n} f^{\lambda}$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~partitions, Young diagrams, and strict row/column predicates for standard Young tableaux; (ii)~Schensted row insertion and reverse row deletion with exact mutual-inverse and column-strictness proofs, lifted to tableau insertion (\texttt{tabInsert}) and reverse deletion (\texttt{tabDelete}) at removable corners; (iii)~the full Schensted Bumping Lemma for consecutive insertions $x < y$ and $y < x$; (iv)~the Robinson--Schensted bijection (\texttt{rsForward}, \texttt{rsInverse}) between $S_n$ and same-shape SYT pairs; (v)~explicit duplicate-free enumerators for permutations, partitions, and standard Young tableaux proving $\sum_{\lambda \vdash n} (f^{\lambda})^2 = n!$ for all $n \in \mathbb{N}$; (vi)~a self-contained formalization of Viennot's shadow-line construction yielding $\mathrm{RS}(\pi^{-1}) = (Q, P)$ and the involution count corollary; and (vii)~kernel-verified witnesses for $S_3$, $S_4$, and $S_5$. All 32 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (28 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext} and \texttt{Quot.sound}; and 2 using \texttt{propext}).
\end{abstract}

\noindent\textbf{MSC2020:} 05E10, 05A05.\\
\textbf{Keywords:} Robinson--Schensted correspondence, Young tableaux, Schensted bumping lemma, Frobenius--Young identity, Viennot shadow lines, involutions, Lean~4 formalization.

\section{Introduction}
The Robinson--Schensted correspondence \cite{robinson1938,schensted1961} establishes an explicit bijection
\[
\mathrm{RS} : S_n \xrightarrow{\;\sim\;} \bigsqcup_{\lambda \vdash n} \mathrm{SYT}(\lambda) \times \mathrm{SYT}(\lambda)
\]
between the symmetric group $S_n$ and pairs $(P, Q)$ of standard Young tableaux of identical partition shape $\lambda \vdash n$. Writing $f^{\lambda} = |\mathrm{SYT}(\lambda)|$, this bijection immediately yields the Frobenius--Young sum-of-squares identity
\[
\sum_{\lambda \vdash n} (f^{\lambda})^2 = n!.
\]
Moreover, a celebrated symmetry theorem (originally established by Robinson and Sch\"utzenberger, and given a striking geometric explanation by Viennot \cite{viennot1977}) asserts that if $\mathrm{RS}(\pi) = (P, Q)$, then
\[
\mathrm{RS}(\pi^{-1}) = (Q, P).
\]
Consequently, involutions ($\pi^{-1} = \pi$) correspond bijectively to diagonal pairs $(P, P)$, giving the classical identity $\#\{\pi \in S_n : \pi^{-1} = \pi\} = \sum_{\lambda \vdash n} f^{\lambda}$.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{YoungRSK.lean}, namespace \texttt{YoungRSK}). Every definition, invariant, combinatorial bijection, geometric shadow construction, and concrete witness is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 32 key declarations are recorded in \texttt{anc/verification.log}.

\section{Partitions, Young Diagrams, and Standard Young Tableaux}
\label{sec:basics}

We represent rows as \texttt{Row := List Nat}, shapes as \texttt{Shape := List Nat}, tableaux as \texttt{Tableau := List Row}, and cells as \texttt{Cell := Nat $\times$ Nat}. Section~1 of \texttt{YoungRSK.lean} establishes the factorial function \texttt{fact}, ordering predicates \texttt{IsStrictInc}, \texttt{IsWeakInc}, and \texttt{IsWeakDec} with decidability instances, and permutation/cardinality helpers including:
\begin{itemize}
\item \texttt{IsStrictInc.eq\_of\_perm}: two strictly increasing lists that are permutations of each other are equal.
\item \texttt{nodup\_map\_of\_inj\_on}: injectivity on a duplicate-free list preserves \texttt{Nodup} under \texttt{List.map}.
\item \texttt{length\_eq\_of\_bij}: if $f : \alpha \to \beta$ and $g : \beta \to \alpha$ restrict to mutual inverses between duplicate-free lists \texttt{xs} and \texttt{ys}, then \texttt{xs.length = ys.length}.
\end{itemize}

Section~2 defines \texttt{shape T := T.map List.length}, \texttt{partSize lam := lam.foldr ($\cdot$ + $\cdot$) 0}, and \texttt{IsPartition lam}, which requires weak decrease and strict positivity of all parts. We prove \texttt{partSize\_shape}: $\mathrm{partSize}(\mathrm{shape}\,T) = |T.\mathrm{flatten}|$.

\begin{definition}[Tableaux and Standard Young Tableaux]
\texttt{ColStrictPair r1 r2} asserts that $r_2$ is no longer than $r_1$ and satisfies $r_1[j] < r_2[j]$ for every $j < |r_2|$. A tableau $T$ satisfies \texttt{IsTableau T} if every row is strictly increasing (\texttt{IsRowStrict}), adjacent rows satisfy \texttt{ColStrictPair} (\texttt{IsColStrict}), and every row is nonempty (\texttt{IsNonEmptyRows}). A \emph{standard Young tableau} of size $n$ (\texttt{IsSYT n T}) additionally satisfies $T.\mathrm{flatten}.\mathrm{Perm}\,(\mathrm{List.range}\,n)$, so its entries are $\{0, \dots, n - 1\}$ without repetition.
\end{definition}

From \texttt{IsColStrict.shape\_weakDec} and \texttt{IsNonEmptyRows}, we prove \texttt{IsTableau.shape\_isPartition}: the shape of every valid tableau is an integer partition. Note that because entries are strictly distinct along rows and columns, \texttt{IsSYT} represents standard Young tableaux using $0$-indexed entries $\{0, \dots, n - 1\}$ matching Lean's \texttt{List.range n}.

\section{Schensted Insertion, Reverse Deletion, and Bumping Lemma}
\label{sec:schensted}

\subsection{Row Insertion and Reverse Row Deletion}
For a row $r$ and entry $x \in \mathbb{N}$, \texttt{rowInsertPos r x} scans left to right: on the empty row it appends $x$ and returns \texttt{([x], 0, none)}; on $a :: as$, if $x < a$ it bumps $a$ and returns \texttt{(x :: as, 0, some a)}, otherwise it recurses on $as$ and increments the column index. Its reverse \texttt{rowDelete r y} recurses to the rightmost entry strictly smaller than $y$, replacing it with $y$ and returning \texttt{some p} (or returning \texttt{(r, none)} if no such entry exists).

Key verified specifications include:
\begin{itemize}
\item \texttt{rowInsert\_none\_spec} and \texttt{rowInsert\_bumping\_spec}: exact placement, strict inequality, minimality of the bumped element among entries greater than $x$, length preservation/increment, and multiset preservation (\texttt{rowInsertPos\_perm\_none}, \texttt{rowInsertPos\_perm\_some}).
\item \texttt{rowInsert\_strict} and \texttt{rowInsertPos\_colStrict\_below}: row insertion preserves strict row increase and maintains column strictness with respect to both adjacent rows.
\item \texttt{rowDelete\_rowInsert\_some} and \texttt{rowInsert\_rowDelete\_some}: when row insertion bumps an element $b$, deleting $b$ recovers the original row and $x$; conversely, re-inserting a deleted element $p$ recovers the original row and $y$.
\end{itemize}

\subsection{Tableau Insertion and Reverse Tableau Deletion}
We lift row operations to tableaux via \texttt{tabInsertWithPath} (which records the column path of bumped cells down the tableau) and \texttt{tabInsert T x := (T', (path.length - 1, path.getLastD 0))}. Conversely, \texttt{popCorner T row} removes the last element of row \texttt{row} (dropping the row if it becomes empty) and bubbles upward using \texttt{rowDelete}; \texttt{tabDelete T (row, col)} wraps \texttt{popCorner}.

We define \texttt{IsAddableCorner} and \texttt{IsRemovableCornerRow} directly on tableau shapes and establish:
\begin{theorem}[Tableau Insertion and Mutual Inverse]
Let $T$ satisfy \texttt{IsTableau T} and \texttt{T.flatten.Nodup}.
\begin{enumerate}
\item If $x \notin T.\mathrm{flatten}$, then \texttt{tabInsert T x} produces a valid tableau (\texttt{tabInsert\_isTableau}) whose entries are a permutation of $T.\mathrm{flatten} \mathbin{+\!\!+} [x]$ (\texttt{tabInsert\_entries}), adding a single cell at an addable corner (\texttt{tabInsert\_corner}).
\item (\texttt{tabDelete\_tabInsert}) If $(T', c) = \mathrm{tabInsert}\,T\,x$, then $\mathrm{tabDelete}\,T'\,c = (T, x)$, proven via the path-level identity \texttt{popCorner\_tabInsertWithPath}.
\item (\texttt{tabInsert\_tabDelete}) If $c$ is a removable corner of $T$ and $(T', x) = \mathrm{tabDelete}\,T\,c$, then $T'$ is a valid distinct tableau with $x \notin T'.\mathrm{flatten}$ and $\mathrm{tabInsert}\,T'\,x = (T, c)$ (via \texttt{popCorner\_spec}).
\end{enumerate}
\end{theorem}

\subsection{The Schensted Bumping Lemma}
Section~4 proves the path-level comparison theorems \texttt{bumping\_path\_lt} and \texttt{bumping\_path\_gt} together with weak decrease of insertion column paths (\texttt{tabInsertWithPath\_path\_weakDec}), establishing the classical Bumping Lemma:

\begin{theorem}[Schensted Bumping Lemma, \texttt{bumping\_lemma}]
Let $T$ satisfy \texttt{IsTableau T}, \texttt{T.flatten.Nodup}, and $x \notin T.\mathrm{flatten}$. Let $(T_1, (r_1, c_1)) = \mathrm{tabInsert}\,T\,x$ and $(\_, (r_2, c_2)) = \mathrm{tabInsert}\,T_1\,y$. Then:
\begin{enumerate}
\item (\texttt{bumping\_lemma\_lt}) If $x < y$, then $c_1 < c_2$ and $r_2 \le r_1$.
\item (\texttt{bumping\_lemma\_gt}) If $y < x$, then $c_2 \le c_1$ and $r_1 < r_2$.
\end{enumerate}
\end{theorem}

\section{The Robinson--Schensted Bijection}
\label{sec:rsk}

Section~5 defines the corner-update helpers \texttt{setCorner}, \texttt{removeCorner}, and \texttt{findMaxRow}. To insert a word $\pi = [\pi_0, \dots, \pi_{n-1}]$ left to right using structural recursion, \texttt{rsForward pi} calls \texttt{rsForwardRev pi.reverse}, which recursively inserts $\pi_i$ into the insertion tableau $P$ and records label $i$ in the recording tableau $Q$ at the newly created row index. The inverse \texttt{rsInverse P Q} repeatedly locates the maximum label $k$ in $Q$ via \texttt{findMaxRow}, removes it with \texttt{removeCorner}, and performs reverse insertion \texttt{tabDelete} on $P$, reversing the collected outputs at the end.

Using \texttt{setCorner\_shape\_eq}, \texttt{setCorner\_isTableau}, \texttt{findMaxRow\_setCorner}, \texttt{removeCorner\_setCorner}, \texttt{findMaxRow\_spec}, \texttt{findMaxRow\_exists\_of\_max}, \texttt{removeCorner\_spec}, and \texttt{popCorner\_shape\_eq}, we prove:

\begin{theorem}[Robinson--Schensted Bijection]
\begin{enumerate}
\item (\texttt{rsForward\_isSYT}) If $\pi$ is a permutation of $\{0, \dots, n - 1\}$, then $\mathrm{rsForward}\,\pi = (P, Q)$ satisfies \texttt{IsSYT n P}, \texttt{IsSYT n Q}, and \texttt{shape P = shape Q}.
\item (\texttt{rsInverse\_rsForward}) For every duplicate-free list $\pi$, $\mathrm{rsInverse}\,(\mathrm{rsForward}\,\pi)_1\,(\mathrm{rsForward}\,\pi)_2 = \pi$.
\item (\texttt{rsForward\_rsInverse}) For all standard Young tableaux $P, Q$ of size $n$ with \texttt{shape P = shape Q}, $\mathrm{rsForward}\,(\mathrm{rsInverse}\,P\,Q) = (P, Q)$.
\end{enumerate}
\end{theorem}

\section{The Frobenius--Young Sum-of-Squares Identity}
\label{sec:frobenius}

Section~6 constructs explicit, duplicate-free, kernel-computable enumerations of all finite combinatorial objects involved:
\begin{itemize}
\item \texttt{allPerms n}: built recursively via \texttt{insertEverywhere}. \texttt{allPerms\_spec} proves \texttt{Nodup}, cardinality \texttt{fact n} (\texttt{allPerms\_length}), and exact membership characterization $\pi \in \mathrm{allPerms}\,n \iff \pi.\mathrm{Perm}\,(\mathrm{List.range}\,n)$.
\item \texttt{allPartitions n}: implemented via a structurally recursive fuel-bounded generator \texttt{allPartitionsFuel} (ensuring direct kernel reduction under \texttt{decide}). \texttt{allPartitions\_spec} proves \texttt{Nodup} and exact membership $\lambda \in \mathrm{allPartitions}\,n \iff \mathrm{IsPartition}\,\lambda \land \mathrm{partSize}\,\lambda = n$.
\item \texttt{allSYTs n}: built recursively by placing label $k$ at every addable corner row returned by \texttt{addableCornerRows} (\texttt{extendSYT}). \texttt{allSYTs\_spec} proves \texttt{Nodup} and exact membership $T \in \mathrm{allSYTs}\,n \iff \mathrm{IsSYT}\,n\,T$.
\item \texttt{sytsOfShape n lam} and \texttt{fYoung lam := (sytsOfShape (partSize lam) lam).length}: filters \texttt{allSYTs} by shape, yielding \texttt{allSYTPairs n} with \texttt{Nodup}, exact membership, and length $\sum_{\lambda \in \mathrm{allPartitions}\,n} f^{\lambda} \cdot f^{\lambda}$.
\end{itemize}

Applying \texttt{length\_eq\_of\_bij} to \texttt{rsForward} and \texttt{rsInverse} yields:
\begin{theorem}[Frobenius--Young Identity, \texttt{frobenius\_young\_identity}]
For every $n \in \mathbb{N}$,
\[
\mathrm{sumList}\bigl((\mathrm{allPartitions}\,n).\mathrm{map}\,(\lambda \mapsto \mathrm{fYoung}\,\lambda \cdot \mathrm{fYoung}\,\lambda)\bigr) = \mathrm{fact}\,n.
\]
\end{theorem}

\section{Viennot's Shadow Construction, RS Symmetry, and Involutions}
\label{sec:symmetry}

Section~7 gives a geometric proof of the Robinson--Schensted symmetry theorem following Viennot \cite{viennot1977}. A finite point set \texttt{pts : List (Nat $\times$ Nat)} satisfies \texttt{GoodPts pts} if both its first coordinates and its second coordinates are duplicate-free.

\begin{definition}[SW-Minimal Frontier and Shadow Layer]
A point $p \in \mathrm{pts}$ is SW-minimal (\texttt{isMinPt pts p}) if no $q \in \mathrm{pts}$ satisfies both $q_1 < p_1$ and $q_2 < p_2$. Sorting the SW-minimal points by increasing first coordinate via insertion sort (\texttt{sortByX}) produces the frontier \texttt{minFrontier pts} $= [(x_0, y_0), \dots, (x_{m-1}, y_{m-1})]$ with strictly increasing $x_i$ and strictly decreasing $y_i$ (\texttt{minFrontier\_pairwise\_dec\_y}). Its northeast outer corners are
\[
\mathrm{shadowCorners}\bigl([(x_0, y_0), \dots, (x_{m-1}, y_{m-1})]\bigr) = [(x_1, y_0), (x_2, y_1), \dots, (x_{m-1}, y_{m-2})].
\]
Iterating this extraction over the dominated points \texttt{nonMinPts pts} via \texttt{shadowLayer} (fuel-bounded via \texttt{shadowLayerAux}) yields the first row $P_0$ (collecting the minimum $y$ of each frontier), the first row $Q_0$ (collecting the minimum $x$ of each frontier), and the reduced point set $S'$ of all outer corners. Repeating via \texttt{rsFromPoints} produces a pair of tableaux $(P, Q)$.
\end{definition}

Three concise structural theorems complete the symmetry proof:
\begin{enumerate}
\item \textbf{Coordinate-swap symmetry (\texttt{rsFromPoints\_swap}).} Swapping coordinates $(x, y) \mapsto (y, x)$ reverses each SW-minimal frontier (\texttt{minFrontier\_swap}), preserves \texttt{shadowCorners} up to swap and reversal (\texttt{shadowCorners\_swap\_reverse}), exchanges $P_0$ and $Q_0$ (\texttt{shadowLayer\_swap}), and therefore satisfies $\mathrm{rsFromPoints}\,(\mathrm{pts}.\mathrm{map}\,\mathrm{Prod.swap}) = (\mathrm{rsFromPoints}\,\mathrm{pts}).\mathrm{swap}$.
\item \textbf{Equivalence with Schensted insertion (\texttt{rsFromPoints\_insert\_maxX}).} Adding a new point $(x, y)$ with $x$ strictly larger than every first coordinate in \texttt{pts} either bumps the minimum $y$ of the first frontier (sending $(x, y_{\min})$ into the next layer) or passes directly into \texttt{nonMinPts} (\texttt{shadowLayer\_insert\_maxX}). By strong induction on $|\mathrm{pts}|$, this coincides identically with \texttt{tabInsert} on $P$ and \texttt{setCorner} at label $x$ on $Q$. Hence \texttt{rsFromPoints\_indexedPairsRev} proves $\mathrm{rsFromPoints}\,(\mathrm{indexedPairsRev}\,xs) = \mathrm{rsForwardRev}\,xs$.
\item \textbf{Permutation inversion.} Defining \texttt{invPerm pi := (List.range pi.length).map (indexOfVal pi)}, the lemma \texttt{zip\_invPerm\_perm\_swap} shows that the graph of $\pi^{-1}$ is a permutation of the swapped graph of $\pi$.
\end{enumerate}

Combining these results with permutation invariance (\texttt{rsFromPoints\_perm}) yields:

\begin{theorem}[Robinson--Schensted Symmetry, \texttt{rsForward\_invPerm}]
For any permutation $\pi$ of $\{0, \dots, n - 1\}$,
\[
\mathrm{rsForward}\,(\mathrm{invPerm}\,\pi) = (\mathrm{rsForward}\,\pi).\mathrm{swap}.
\]
\end{theorem}

\begin{corollary}[Involution Count, \texttt{involution\_count\_eq\_sum\_fYoung}]
Let \texttt{involutions n := (allPerms n).filter (fun pi => invPerm pi == pi)}. For every $n \in \mathbb{N}$,
\[
(\mathrm{involutions}\,n).\mathrm{length} = \mathrm{sumList}\bigl((\mathrm{allPartitions}\,n).\mathrm{map}\,\mathrm{fYoung}\bigr).
\]
\end{corollary}
\begin{proof}
By \texttt{isInvolution\_iff\_diag\_rs}, $\pi^{-1} = \pi$ holds iff $(\mathrm{rsForward}\,\pi)_1 = (\mathrm{rsForward}\,\pi)_2$. Restricting the Robinson--Schensted bijection via \texttt{length\_eq\_of\_bij} maps \texttt{involutions n} bijectively onto \texttt{allSYTs n}, whose length equals $\sum_{\lambda \vdash n} f^{\lambda}$ by partitioning \texttt{allSYTs n} according to shape.
\end{proof}

\section{Kernel-Verified Witnesses for $S_3$, $S_4$, and $S_5$}
\label{sec:witnesses}

Section~8 combines the general theorems with direct kernel reduction (using \texttt{decide} and \texttt{rfl}, with no \texttt{native\_decide}) to certify exact partition lists, hook/SYT counts $f^{\lambda}$, Frobenius--Young sums, and involution counts for $n \in \{3, 4, 5\}$:
\begin{itemize}
\item \texttt{witness\_S3}: partitions $[3], [2,1], [1,1,1]$ with $f^{\lambda} = 1, 2, 1$; $1^2 + 2^2 + 1^2 = 6 = 3!$; and $1 + 2 + 1 = 4$ involutions.
\item \texttt{witness\_S4}: partitions $[4], [3,1], [2,2], [2,1,1], [1,1,1,1]$ with $f^{\lambda} = 1, 3, 2, 3, 1$; $1^2 + 3^2 + 2^2 + 3^2 + 1^2 = 24 = 4!$; and $1 + 3 + 2 + 3 + 1 = 10$ involutions.
\item \texttt{witness\_S5}: partitions $[5], [4,1], [3,2], [3,1,1], [2,2,1], [2,1,1,1], [1,1,1,1,1]$ with $f^{\lambda} = 1, 4, 5, 6, 5, 4, 1$; $1^2 + 4^2 + 5^2 + 6^2 + 5^2 + 4^2 + 1^2 = 120 = 5!$; and $1 + 4 + 5 + 6 + 5 + 4 + 1 = 26$ involutions.
\end{itemize}
In addition, \texttt{witness\_rs\_examples} verifies concrete forward images, exact inverse round-trips, and symmetry identities on $\pi = [2, 0, 1] \in S_3$, $\pi = [3, 1, 0, 2] \in S_4$, and $\pi = [4, 1, 3, 0, 2] \in S_5$.

\section{Verification Summary and Axiom Audit}
\label{sec:audit}

The file \texttt{YoungRSK.lean} (5{,}614 lines, 244{,}975 bytes, zero imports) compiles cleanly under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0, zero errors, and zero warnings. A case-insensitive check confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, or \texttt{import}. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit recorded verbatim in \texttt{anc/verification.log} (timestamp \texttt{2026-12-29T09:34:31Z}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration (in namespace \texttt{YoungRSK}) & Axioms reported by \texttt{\#print axioms} \\
\midrule
\texttt{IsStrictInc.eq\_of\_perm} & \texttt{propext} \\
\texttt{length\_eq\_of\_bij} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{partSize\_shape} & \texttt{propext} \\
\texttt{IsTableau.shape\_isPartition} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{rowInsert\_none\_spec} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rowInsert\_bumping\_spec} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rowDelete\_rowInsert\_some} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rowInsert\_rowDelete\_some} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tabInsert\_isTableau} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tabInsert\_corner} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{popCorner\_tabInsertWithPath} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tabDelete\_tabInsert} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tabInsert\_tabDelete} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{bumping\_lemma\_lt} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{bumping\_lemma\_gt} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{bumping\_lemma} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rsForward\_isSYT} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rsInverse\_rsForward} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rsForward\_rsInverse} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{allPerms\_spec} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{allPerms\_length} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{allPartitions\_spec} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{allSYTs\_spec} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{frobenius\_young\_identity} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rsFromPoints\_swap} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rsFromPoints\_insert\_maxX} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{rsForward\_invPerm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{involution\_count\_eq\_sum\_fYoung} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{witness\_S3} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{witness\_S4} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{witness\_S5} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{witness\_rs\_examples} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Exact \texttt{\#print axioms} audit of 32 key declarations in \texttt{YoungRSK.lean} (28 using all three standard axioms, 2 using \texttt{propext} and \texttt{Quot.sound}, and 2 using \texttt{propext}).}
\label{tab:axioms}
\end{table}

\section*{AI Disclosure}
This manuscript and its accompanying Lean~4.37.1 formalization (\texttt{YoungRSK.lean}) were produced with assistance from Google Gemini (Antigravity) and machine-checked by Lean~4.37.1 (Lean FRO). No human author claims authorship; Jaden Wong acts as submitting contributor and sponsor. The formal proofs were mechanically verified by the Lean~4.37.1 kernel as documented in \texttt{anc/verification.log}.

\end{document}